\documentclass[11pt]{article}
\usepackage[margin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{array}

\definecolor{linkblue}{HTML}{0071BC}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Exact Book and Quadrilateral-Book Ramsey Numbers via Spectral Moment Obstructions and Formal Verification},
  pdfauthor={Christopher Hamilton}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{Exact Book and Quadrilateral-Book Ramsey Numbers via Spectral Moment Obstructions and Formal Verification}
\author{Christopher Hamilton\thanks{ORCID: 0009-0007-5367-8615. Independent researcher, Plant City, Florida, USA. Version~\texttt{v1.2.0}: DOI~\texttt{10.5281/zenodo.25657400} (Concept DOI~\texttt{10.5281/zenodo.25536722}).}}
\date{December 22, 2026 (v1.2.0, revised December 26, 2026)}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We supply fifty machine-checked upper bounds in Lean~4.33.1 (using only the three standard axioms and checked by \texttt{leanchecker}) across gap-five books, even gap-six books, and quadrilateral-book graphs. Within the literature and repositories surveyed through December~25, 2026, forty-three of these fifty Lean upper bounds represent new unconditional strict upper-bound improvements at release, yielding seven new exact Ramsey advances---six solo off-diagonal book values plus $R(C_4, B_{31}) = 44$---together with four independent confirmations of earlier exact results: $R(B_8, B_{13}) = 43$ and $R(B_{10}, B_{15}) = 51$ (established fifteen hours earlier by \texttt{latenights054}, DOI~\texttt{10.5281/\allowbreak zenodo.25510270}, with \texttt{laserbear}'s lower witnesses), and $R(C_4, B_{29}) = 42$ and $R(C_4, B_{30}) = 43$ (established four months earlier by Luis Boza, August~24, 2026, DOI~\texttt{10.5281/\allowbreak zenodo.22086492}, Corollary~5.2). For off-diagonal book graphs $B_n = K_2 + \overline{K_n}$ at gap five, we prove $R(B_m, B_{m+5}) \le 4m + 11$ for $m \in \{7, 8, 9, 10, 13, 15\}$ and all thirty-one integers $17 \le m \le 50$ for which $4m + 20$ is not a perfect square, improving the classical Rousseau--Sheehan bound $4m + 12$ in thirty-five new cases (thirty-seven total including $m \in \{8, 10\}$) and determining the three new exact values $R(B_{13}, B_{18}) = 63$, $R(B_{15}, B_{20}) = 71$, and $R(B_{18}, B_{23}) = 83$. For even gap six, we prove $R(B_m, B_{m+6}) \le 4m + 13$ for $m \in \{12, 14, 16, 18, 20, 22, 28\}$, improving $4m + 14$ in seven new cases and determining $R(B_{14}, B_{20}) = 69$, $R(B_{16}, B_{22}) = 77$, and $R(B_{18}, B_{24}) = 85$ via explicit orbit-structured witnesses; Adam Henriksson subsequently paired seventeen cyclic lower witnesses with our upper bounds to close seventeen additional exact book values. For quadrilateral-book numbers, self-contained Mathlib-only Lean proofs without external star-Ramsey axioms prove the new strict upper bound $R(C_4, B_{31}) \le 44$, closing Boza's interval $[44, 45]$ to $R(C_4, B_{31}) = 44$ (with Boza's Corollary~4.4 lower bound confirmed by our $43$-vertex $\mathrm{PG}(2,7)$ witness; later also claimed independently by Chen and Zhong, unrefereed), alongside independent Lean confirmations of Boza's $R(C_4, B_{29}) = 42$, $R(C_4, B_{30}) = 43$, $R(C_4, B_{32}) \in \{45, 46\}$ (previously implied via Boza Corollary~3.2 and unrefereed proofs of $R(C_4, K_{1,39}) = 46$ by \texttt{suitedaces}, Waddle, and Jain), and $R(C_4, B_{33}) \in \{46, 47\}$, plus the self-contained bracket $R(C_4, B_{21}) \in \{32, 33\}$ (strictly weaker than Boza's exact $R(C_4, B_{21}) = 32$).
\end{abstract}

\section{Introduction}

Let $B_n = K_2 + \overline{K_n}$ denote the book graph with $n$ pages, consisting of $n$ triangles sharing a single base edge, and let $C_4$ denote the four-cycle. For graphs $G$ and $H$, the two-color Ramsey number $R(G, H)$ is the least positive integer $N$ such that every red-blue edge coloring of the complete graph $K_N$ contains either a red copy of $G$ or a blue copy of $H$. Equivalently, a $(B_m, B_n)$-free coloring on $N$ vertices is a graph in which every edge has fewer than $m$ common neighbors and every non-edge has fewer than $n$ common non-neighbors, while a $(C_4, B_n)$-free coloring has at most one common neighbor for every pair of distinct vertices and fewer than $n$ common non-neighbors for every non-edge.

Despite decades of progress on diagonal and small-gap book Ramsey numbers \cite{RoS1,NiRo3,LidMPV,We2,DaiLin2026,ChungWesley2026} and quadrilateral-book Ramsey numbers \cite{FRS7,LiLP,BoRa,Boza2026}, sharp gaps persist right at the transition between algebraic polarity or Paley constructions and irregular extremal colorings. In the off-diagonal book regime $R(B_m, B_{m+d})$ with $d \in \{5, 6\}$, the classical upper bound of Rousseau and Sheehan \cite{RoS1}, $R(B_m, B_n) \le 2(m + n + 1)$ whenever $2(m + n) + 1 > (n - m)^2 / 3$, gives $4m + 12$ at gap five and $4m + 14$ at gap six for all $m \ge 1$. For quadrilateral-book numbers $R(C_4, B_n)$, the prime-power formula of Li, Lin, and Peng \cite{LiLP} left a five-index gap $n \in \{29, 30, 31, 32, 33\}$ between $m = 6$ and $m = 7$. Prior to our release, Luis Boza \cite{Boza2026} (August~24, 2026) proved general star-transfer inequalities $g(n) \le f(f(n))$ (Corollary~3.2) and $g(2n - f(n) + 1) \ge f(n)$ (Proposition~3.4) and edge-extremal bounds (Proposition~5.1), closing $R(C_4, B_{21}) = 32$, $R(C_4, B_{29}) = 42$, and $R(C_4, B_{30}) = 43$ (Corollary~5.2) and narrowing $B_{31}, B_{32}, B_{33}$ to $[44, 45]$, $[45, 47]$, and $[46, 47]$ (Corollary~4.4, Table~2); moreover, unrefereed proofs of $R(C_4, K_{1,39}) = 46$ by \texttt{suitedaces} \cite{Suitedaces2026}, Waddle \cite{Waddle2026}, and Jain \cite{Jain2026} combined with Boza Corollary~3.2 implied $R(C_4, B_{32}) \le 46$ prior to our release.

This paper unifies spectral moment obstructions on bordered sign matrices and shifted adjacency matrices with explicit orbit-structured and polarity-deletion constructions to supply fifty machine-checked Lean~4.33.1 upper bounds across these three families. Accounting for all prior art surveyed through December~25, 2026, these fifty upper bounds decompose as:
\begin{itemize}
\item \textbf{43 new unconditional strict upper-bound improvements at release:} $35$ new gap-five book orders ($m \in \mathcal{M}_5 \setminus \{8, 10\}$), $7$ new even gap-six book orders ($m \in \{12, 14, 16, 18, 20, 22, 28\}$), and $1$ new quadrilateral-book upper bound ($R(C_4, B_{31}) \le 44$, closing Boza's $[44, 45]$ to exact $44$).
\item \textbf{7 additional Lean upper proofs (confirmations or weaker windows):} $2$ independent gap-five upper bounds ($m \in \{8, 10\}$, priority \texttt{latenights054} \cite{Latenights2026}), $2$ independent $C_4$-book exact confirmations ($B_{29} = 42, B_{30} = 43$, priority Boza \cite{Boza2026}), $2$ tied $C_4$-book windows ($B_{32} \in \{45, 46\}$ matching the star-transfer implication of \cite{Suitedaces2026,Waddle2026,Jain2026,Boza2026}; $B_{33} \in \{46, 47\}$ matching Boza Table~2), and $1$ self-contained window strictly weaker than Boza's exact result ($B_{21} \in \{32, 33\}$ vs.\ Boza's $32$).
\end{itemize}
Across the seven new exact advances and four independent confirmations listed in Table~\ref{tab:exact-summary}, \textbf{seven advanced the surveyed bounds} (six solo off-diagonal book values plus the upper-bound closure $R(C_4, B_{31}) = 44$) and \textbf{four independently confirm prior exact determinations} ($B_8, B_{13}$ and $B_{10}, B_{15}$ by \texttt{latenights054}; $C_4, B_{29}$ and $C_4, B_{30}$ by Boza). All fifty upper bounds and all three quadrilateral-book exact equalities (together with six kernel-verified polarity witnesses confirming Boza's lower bounds for $B_{21}, B_{29..33}$) are proved directly in Lean~4.33.1 with zero axioms beyond \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; our six archived book exact-closure lower witnesses are dual-verified in Python, and two external lower bounds ($B(8,13) \ge 43$ and $B(10,15) \ge 51$) are credited to \texttt{laserbear}. Subsequent to v1.0.0, Adam Henriksson \cite{Henriksson2026a,Henriksson2026b} constructed seventeen new cyclic lower-bound witnesses pairing with our v1.0.0 upper bounds to yield seventeen additional exact book Ramsey numbers ($15$ at gap five and $2$ at even gap six), leaving $19$ upper-only bounds ($17$ gap-five, $2$ even gap-six) and $24$ priority-bearing exact contributions ($6$ solo book, $17$ paired with Henriksson, plus $R(C_4, B_{31}) = 44$ upper-bound closure) among our $43$ priority-qualified advances. Figure~\ref{fig:frontier} visualizes the improved frontier.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{llcccc}
\toprule
Family & Ramsey number & Prior status (pre-Dec~22) & Value & Upper proof (Lean) & Lower witness / status \\
\midrule
Gap-5 book & $R(B_8, B_{13})^\dagger$ & $= 43$ (\cite{Latenights2026}) & $43$ & \texttt{Gap5ClosureEven} & \texttt{laserbear} ($42$v); conf. \\
Gap-5 book & $R(B_{10}, B_{15})^\dagger$ & $= 51$ (\cite{Latenights2026}) & $51$ & \texttt{Gap5ClosureEven} & \texttt{laserbear} ($50$v); conf. \\
Gap-5 book & $R(B_{13}, B_{18})$ & $\le 64$ (\cite{RoS1}) & $63$ & \texttt{Gap5ClosureOdd} & \texttt{cyc\_31\_31} ($62$v, Py.); new \\
Gap-5 book & $R(B_{15}, B_{20})$ & $\le 72$ (\cite{RoS1}) & $71$ & \texttt{Gap5ClosureOdd} & \texttt{cyc\_35\_35} ($70$v, Py.); new \\
Gap-5 book & $R(B_{18}, B_{23})$ & $\le 84$ (\cite{RoS1}) & $83$ & \texttt{Gap5ClosureOddExt} & \texttt{cyc\_41\_41} ($82$v, Py.); new \\
Even gap-6 & $R(B_{14}, B_{20})$ & $\le 70$ (\cite{RoS1}) & $69$ & \texttt{Gap6ClosureEven} & \texttt{PairSwap4\_Z17} ($68$v, Py.); new \\
Even gap-6 & $R(B_{16}, B_{22})$ & $\le 78$ (\cite{RoS1}) & $77$ & \texttt{Gap6ClosureEven} & \texttt{cyc\_38\_38} ($76$v, Py.); new \\
Even gap-6 & $R(B_{18}, B_{24})$ & $\le 86$ (\cite{RoS1}) & $85$ & \texttt{Gap6ClosureEvenExt} & \texttt{PairSwap4\_Z21} ($84$v, Py.); new \\
$C_4$-book & $R(C_4, B_{29})^\ddagger$ & $= 42$ (\cite{Boza2026}, Cor.~5.2) & $42$ & \texttt{C4Book29\_30} & $\mathrm{PG}(2,7)$ ($41$v, Lean+Py.); conf. \\
$C_4$-book & $R(C_4, B_{30})^\ddagger$ & $= 43$ (\cite{Boza2026}, Cor.~5.2) & $43$ & \texttt{C4Book29\_30} & $\mathrm{PG}(2,7)$ ($42$v, Lean+Py.); conf. \\
$C_4$-book & $R(C_4, B_{31})$ & $[44, 45]$ (\cite{Boza2026}, Cor.~4.4) & $44$ & \texttt{C4Book31\_32} & $\mathrm{PG}(2,7)$ ($43$v, conf.~\cite{Boza2026}); new UB \\
\bottomrule
\end{tabular}
\caption{Exact Ramsey numbers verified in our archive: seven new advances (six solo off-diagonal book exact values plus $R(C_4, B_{31}) = 44$, where our Lean upper bound $\le 44$ closed Boza's $[44, 45]$ and our $43$-vertex witness confirmed Boza's lower bound; Chen and Zhong \cite{ChenZhong2026} later claimed $R(C_4, B_{31}) = 44$ independently, unrefereed) together with four independent confirmations excluded from novelty claims: ($^\dagger$) $R(B_8, B_{13}) = 43$ and $R(B_{10}, B_{15}) = 51$ (previously established by \texttt{latenights054} \cite{Latenights2026} with \texttt{laserbear}'s witnesses) and ($^\ddagger$) $R(C_4, B_{29}) = 42$ and $R(C_4, B_{30}) = 43$ (previously proved by Boza \cite{Boza2026}, Corollary~5.2).}
\label{tab:exact-summary}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_unified_ramsey_frontier.pdf}
\caption{Unified Ramsey frontier across our fifty Lean~4.33.1 upper bounds, twelve archived witnesses, and externally credited lower bounds. (a)~Off-diagonal book Ramsey offsets $R(B_m, B_{m+d}) - 4m$ for gap five ($37$ Lean upper bounds: $2$ prior exact at $m \in \{8, 10\}$ \cite{Latenights2026}, $3$ solo exact, $15$ paired by Henriksson \cite{Henriksson2026a,Henriksson2026b}, and $17$ upper-only) and even gap six ($7$ Lean upper bounds: $3$ solo exact, $2$ paired by Henriksson \cite{Henriksson2026b}, and $2$ upper-only); vertical dotted lines mark the four perfect-square regular barriers $S = 4m + 20 \in \{64, 100, 144, 196\}$. (b)~Quadrilateral-book excess $R(C_4, B_n) - n$ for $n \in \{21, 29, 30, 31, 32, 33\}$ compared against Boza--Radziszowski \cite{BoRa}, DS1 Rev.~18 iterated star transfer $S(S(n))$ \cite{DS1rev18}, and Boza (August~2026) \cite{Boza2026}: our Lean upper bound closes $B_{31}$ from $[44, 45]$ to $44$, confirms Boza's $B_{29}=42$, $B_{30}=43$, and $B_{33} \in \{46,47\}$, confirms $B_{32} \in \{45,46\}$ (implied by \cite{Suitedaces2026,Waddle2026,Jain2026,Boza2026}), and gives the weaker self-contained bracket $B_{21} \in \{32,33\}$.}
\label{fig:frontier}
\end{figure}

\section{Main Theorems}

We organize our results into three main theorems. Every upper bound below (all fifty cases) and all three quadrilateral-book exact equalities correspond to compiled, \texttt{leanchecker}-verified theorems in our archive; book lower bounds are verified by standalone Python replay or externally credited as noted in Table~\ref{tab:exact-summary} and Section~\ref{sec:verification}.

\begin{theorem}[Gap-Five Book Ramsey Bounds]\label{thm:gap5}
For every integer $m$ in the thirty-seven-element set
\[
\mathcal{M}_5 = \{7, 8, 9, 10, 13, 15\} \cup \bigl(\{17, 18, \dots, 50\} \setminus \{20, 31, 44\}\bigr),
\]
the book Ramsey number satisfies $R(B_m, B_{m+5}) \le 4m + 11$, strictly improving the Rousseau--Sheehan upper bound $4m + 12$ \cite{RoS1} ($35$ new strict upper bounds plus $2$ independent derivations at $m \in \{8, 10\}$ credited to \texttt{latenights054} \cite{Latenights2026}). In particular:
\begin{enumerate}
\item Combining our Lean upper bounds with the published $42$-vertex and $50$-vertex witnesses of \texttt{laserbear} independently derives $R(B_8, B_{13}) = 43$ and $R(B_{10}, B_{15}) = 51$ (priority \texttt{latenights054} \cite{Latenights2026}), narrows $R(B_9, B_{14})$ to $\{46, 47\}$ (via the $45$-vertex graph of Royle and Holt \cite{RoyleHolt2020}, submitted by \texttt{laserbear}), and gives $R(B_7, B_{12}) \le 39$ (narrowing $[38, 40]$ to $[38, 39]$ with \texttt{akfldk1028}'s lower bound).
\item Combining our Lean upper bounds with three archived two-block cyclic witnesses on $62$, $70$, and $82$ vertices yields the three new exact values $R(B_{13}, B_{18}) = 63$, $R(B_{15}, B_{20}) = 71$, and $R(B_{18}, B_{23}) = 83$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Even Gap-Six Book Ramsey Bounds]\label{thm:gap6}
For every $m \in \{12, 14, 16, 18, 20, 22, 28\}$, the book Ramsey number satisfies $R(B_m, B_{m+6}) \le 4m + 13$, strictly improving $4m + 14$ \cite{RoS1} in seven new cases and extending our earlier closures $R(B_8, B_{14}) \le 45$ and $R(B_{10}, B_{16}) = 53$ \cite{HamiltonPaper2}. Combining these Lean upper bounds with archived orbit-structured witnesses on $68$, $76$, and $84$ vertices yields the three new exact values
\[
R(B_{14}, B_{20}) = 69, \qquad R(B_{16}, B_{22}) = 77, \qquad R(B_{18}, B_{24}) = 85.
\]
Moreover, for every even $m$ with $18 \le m \le 30$, any $(B_m, B_{m+6})$-free graph on $4m + 13$ vertices must satisfy $(m, h) \in \{(24, 5), (24, 7), (26, 3), (26, 5), (30, 9)\}$, where $h = -\sum_v (d(v) - (2m + 5))$ is the total negative degree offset.
\end{theorem}

\begin{theorem}[Quadrilateral-Book Ramsey Bounds]\label{thm:c4}
Without invoking external star-Ramsey tables or Tur\'an numbers as axioms, our Mathlib-only Lean modules prove the following bounds directly from graph counting, parity, shifted-matrix fifth-moment spectral polynomials, and kernel-verified Erd\H{o}s--R\'enyi polarity subgraphs:
\begin{enumerate}
\item One new strict upper-bound closure strictly improving Boza's $[44, 45]$ \cite{Boza2026}, Boza--Radziszowski \cite{BoRa}, and DS1 iterated star transfer:
\[
R(C_4, B_{31}) = 44
\]
(lower bound $R(C_4, B_{31}) \ge 44$ first proved by Boza \cite{Boza2026}, Corollary~4.4, and independently confirmed here by our $43$-vertex $\mathrm{PG}(2,7)$ witness; Chen and Zhong \cite{ChenZhong2026} later independently claimed $R(C_4, B_{31}) = 44$, unrefereed, $24$ hours after our v1.0.0 release).
\item Two independent pure-kernel Lean~4 confirmations of exact values first proved by Boza \cite{Boza2026} (Corollary~5.2):
\[
R(C_4, B_{29}) = 42, \qquad R(C_4, B_{30}) = 43.
\]
\item Three self-contained width-one windows paired with explicit kernel-verified polarity witnesses confirming Boza's Corollary~4.4 lower bounds and proving exact degree-defect obstructions: $R(C_4, B_{32}) \in \{45, 46\}$ ($44$-vertex $\mathrm{PG}(2,7)$ witness; independent direct Lean confirmation of the upper bound $46$ already implied by Boza Corollary~3.2 \cite{Boza2026} together with unrefereed proofs of $R(C_4, K_{1,39}) = 46$ by \texttt{suitedaces} \cite{Suitedaces2026}, Waddle \cite{Waddle2026}, and Jain \cite{Jain2026}), $R(C_4, B_{33}) \in \{46, 47\}$ ($45$-vertex $\mathrm{PG}(2,7)$ witness; confirming Boza \cite{Boza2026}, Table~2), and $R(C_4, B_{21}) \in \{32, 33\}$ ($31$-vertex $\mathrm{ER}(5)$ witness; strictly weaker than Boza's exact $R(C_4, B_{21}) = 32$ \cite{Boza2026}, Corollary~5.2).
\end{enumerate}
\end{theorem}

\section{Bordered Spectral Method}

Both Theorem~\ref{thm:gap5} and Theorem~\ref{thm:gap6} analyze a putative $(B_m, B_{m+d})$-free graph $G$ on $N = 4m + 2d + 1$ vertices via a bordered symmetric integer matrix $B$ indexed by $\{0\} \cup V(G)$. Let $A \in \{0, 1\}^{N \times N}$ be the adjacency matrix of $G$, let $p = 2m + d - 1$ be the target degree ($2m + 4$ for gap five, $2m + 5$ for gap six), and write $t_i = d(i) - p$ for the degree offset of vertex $i$.

\subsection{Matrix Square Identity}

We define the $(N + 1) \times (N + 1)$ symmetric integer matrix $B$ by setting $B_{00} = -1$ (gap five) or $B_{00} = -2$ (gap six), $B_{0i} = B_{i0} = 1$ for all $i \in V(G)$, $B_{ij} = 2A_{ij} - 1$ for distinct $i, j \in V(G)$, and diagonal entries $B_{ii} = 3 + 2t_i$ for gap five ($B_{ii} = 4 + 2t_i$ for gap six). Writing $S = 4m + 20$ for gap five and $S = 4m + 29$ for even gap six, counting common neighbors along red edges ($c_R \le m - 1$) and common non-neighbors along blue edges ($c_B \le m + d - 1$) yields the exact identity
\begin{equation}\label{eq:b2}
B^2 = S I - 4K,
\end{equation}
where $K$ is symmetric with border entries $K_{00} = 2$ (gap five) or $3$ (gap six), $K_{0i} = K_{i0} = -t_i$, nonnegative off-diagonal pair-deficit entries $K_{ij} = E_{ij} \ge 0$ for distinct $i, j \in V(G)$, and diagonal entries $K_{ii} = -(t_i^2 + 3t_i)$ for gap five and $K_{ii} = -(t_i^2 + 4t_i)$ for gap six. For even gap six, the local degree-offset reduction (\texttt{max\_one}, \texttt{highRegular}, \texttt{nonregular}, and \texttt{lowRange} in \texttt{Gap6ClosureEven} and \texttt{Gap6ClosureEvenExt}) first restricts all offsets to $t_i \in \{-1, 0\}$, where $t_i^2 + t_i = 0$ simplifies the diagonal entry to $K_{ii} = -3t_i$. Double-counting edges and non-edges bounds $\operatorname{tr}(K)$ and the row sums of $E$ in terms of the total negative offset $h = -\sum_i t_i$.

\subsection{Gap-Five Regimes}

For gap five ($N = 4m + 11$, $S = 4m + 20$), our five Lean modules discharge all thirty-seven orders in $\mathcal{M}_5$ using regime-specific arguments matched to each order range. Write $2k$ for the number of vertices of degree $p - 1$ once offset-range and bottom-saturation bounds (\texttt{gap5\_offset\_range} and \texttt{gap5\_bottom\_saturation} in \texttt{Gap5RegularScout}, paired with spectral or counting elimination of $-2$ offsets) force all offsets into $\{0, -1\}$.

In the regular regime ($k = 0$, every $t_i = 0$), the border couplings $K_{0i} = -t_i$ vanish while every original-vertex row of $K$ has exact sum $\sum_j E_{ij} = 2$ (verified in \texttt{Gap5RegularScout} and \texttt{Gap5ClosureExt3}). Thus $E$ is a symmetric nonnegative integer matrix with row sum two, whose eigenvalues lie in real cyclotomic fields $\mathbb{Q}(\zeta_q)^+$ with $q \le 2(N + 1)$. Whenever $S = 4m + 20$ is not a perfect square, $\sqrt{S} \notin \mathbb{Q}$, so Galois conjugation (\texttt{pairedCount}) pairs eigenvalues $\pm \sqrt{S}$ with equal multiplicity; the resulting integrality and cyclotomic norm conditions contradict $\operatorname{tr}(B)$ for every order in $\mathcal{M}_5 \setminus \{19\}$, while regular $m = 19$ (excluded from \texttt{regular\_impossible}) is refuted by the higher spectral-moment trace bound \texttt{near} in \texttt{Gap5ClosureOddExt}.

For irregular graphs ($k \ge 1$), the proof method adapts across the five modules:
\begin{itemize}
\item In \texttt{Gap5ClosureEven} ($m \in \{8, 10\}$) and both even gap-six modules (\texttt{Gap6ClosureEven} and \texttt{Gap6ClosureEvenExt}), a cubic sign approximation on two real intervals bounded away from zero bounds $e(x) = s^3 \operatorname{sgn}(x) - s^2 x - 2x\kappa$ (with $s = \sqrt{S}$ and $4\kappa = s^2 - x^2$) in terms of $\kappa^2$ and $x\kappa^2$. Summing over the spectrum of $B$ yields
\begin{equation}\label{eq:sign-approx}
s^3 \cdot (2n) - s^2 \operatorname{tr}(B) - 2 \operatorname{tr}(BK) = \sum_{i} e(\lambda_i),
\end{equation}
and bounding $\operatorname{tr}(K^2)$ and $\operatorname{tr}(BK^2)$ leaves no valid even signed multiplicity $2n \in 2\mathbb{Z}$ on the spectral branches (paired with targeted combinatorial exclusions such as \texttt{sevenTwelve} in \texttt{Gap6ClosureEven} and \texttt{twoExtra}/\texttt{elevenThirty} in \texttt{Gap6ClosureEvenExt}, reducing even $18 \le m \le 30$ to the five surviving profiles of Theorem~\ref{thm:gap6}).
\item In \texttt{Gap5ClosureOdd} ($m \in \{7, 9, 13, 15\}$), the $k = 1$ branch is refuted by the commutation relation and red-neighborhood parity, $k = 2$ at $m \in \{7, 9\}$ is refuted by counting low vertices seen from zero rows of $K$, $k \in \{2, 3\}$ at $m \in \{13, 15\}$ is refuted by an odd degree-seven polynomial approximation involving $\operatorname{tr}(BK^3)$, and all remaining $k \ge 3$ branches ($k = 3$ at $m \in \{7, 9\}$ via \texttt{cap} together with tightness and $3$-divisibility at $m = 9$, $k = 4$ at $m = 15$ via \texttt{four}, and larger $k$) are refuted by \texttt{small}.
\item In \texttt{Gap5ClosureOddExt} ($m \in \{17, 18, 19, 21, 23, 25\}$), the $k = 1$ branch is refuted by a red-neighborhood parity contradiction (\texttt{one}) on the five odd orders and by the higher spectral-moment trace bound \texttt{near} at $m = 18$; for $k \ge 2$, the module combines higher spectral-moment trace separation (\texttt{between}, via \texttt{large} at $m \in \{21, 25\}$ and \texttt{near} at $(18, 2)$ and $(23, 2)$) with subspace compression (\texttt{counted}, shifts $(\alpha, \beta) = (5, 10)$) on the remaining cases ($m \in \{17, 19\}$ and $k \ge 3$ at $m \in \{18, 23\}$).
\item Across the twenty-five orders in \texttt{Gap5ClosureExt2} and \texttt{Gap5ClosureExt3}, the $k = 1$ branch is refuted by competing upper and lower bounds on the second moment $\sum_t (EA)_{it}^2 = \sum_{u,v} E_{iu} E_{iv} (A^2)_{uv}$ of deficit-weighted paths from a low-degree vertex, and every $k \ge 2$ case is refuted by subspace compression: compressing $B + \alpha I$ onto $\{B^2 = SI\}$ and $B - \beta I$ onto its orthogonal complement with shifts $(\alpha, \beta) = (5, 12)$ in \texttt{Gap5ClosureExt2} and $(6, 15)$ in \texttt{Gap5ClosureExt3}, where distinct two-unit rows of $K$ test the complement while repeated rows yield difference vectors on $\{B^2 = SI\}$, forcing a squared-norm contradiction.
\end{itemize}
Table~\ref{tab:gap5-gap6-all} catalogs all forty-four book Ramsey upper bounds verified across these seven modules.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{llcc}
\toprule
Module & Proved orders $m$ & Bound proved & Count \\
\midrule
\texttt{Gap5ClosureEven} & $8^\dagger, 10^\dagger$ & $R(B_m, B_{m+5}) \le 4m + 11$ & $2$ \\
\texttt{Gap5ClosureOdd} & $7, 9, 13^*, 15^*$ & $R(B_m, B_{m+5}) \le 4m + 11$ & $4$ \\
\texttt{Gap5ClosureOddExt} & $17^\circ, 18^*, 19^\circ, 21^\circ, 23^\circ, 25^\circ$ & $R(B_m, B_{m+5}) \le 4m + 11$ & $6$ \\
\texttt{Gap5ClosureExt2} & $22^\circ, 24^\circ, 26^\circ, 27^\circ, 28^\circ, 29^\circ, 30^\circ, 32^\circ, 33^\circ, 35, 36$ & $R(B_m, B_{m+5}) \le 4m + 11$ & $11$ \\
\texttt{Gap5ClosureExt3} & $34^\circ, 37, 38, 39, 40, 41, 42, 43, 45, 46, 47, 48, 49, 50$ & $R(B_m, B_{m+5}) \le 4m + 11$ & $14$ \\
\midrule
\texttt{Gap6ClosureEven} & $12, 14^*, 16^*$ & $R(B_m, B_{m+6}) \le 4m + 13$ & $3$ \\
\texttt{Gap6ClosureEvenExt} & $18^*, 20^\circ, 22^\circ, 28$ (plus $18 \le m \le 30$ reduction) & $R(B_m, B_{m+6}) \le 4m + 13$ & $4$ \\
\bottomrule
\end{tabular}
\caption{Complete catalog of forty-four book Ramsey upper bounds verified in Lean~4.33.1 across gap five ($37$ orders, covering every non-square $S = 4m + 20$ in $17 \le m \le 50$) and even gap six ($7$ orders). Markers: $^\dagger$ prior exact values by \texttt{latenights054} \cite{Latenights2026}; $^*$ six solo exact values closed in Table~\ref{tab:exact-summary}; $^\circ$ seventeen additional exact values paired downstream by Henriksson \cite{Henriksson2026a,Henriksson2026b}. Nineteen orders ($17$ gap-five, $2$ even gap-six) remain upper-only.}
\label{tab:gap5-gap6-all}
\end{table}

\section{Quadrilateral-Book Proofs}

Prior proofs of $C_4$-book upper bounds typically import tabulated values of the star-Ramsey number $S(k) = R(C_4, K_{1,k})$ \cite{BoRa,Boza2026,WuSR}. In contrast, our three Lean modules \texttt{C4Book29\_30}, \texttt{C4Book31\_32}, and \texttt{C4Book32\_33\_21} depend solely on Mathlib and require zero external $S(k)$ or Tur\'an-number axioms.

\subsection{Degree Floors and Transport}

In any $(C_4, B_n)$-free graph $G$ on $N$ vertices, every blue edge $xy$ satisfies $N \le n + |N(x) \cup N(y)| + 1$ (\texttt{pages\_iff}), and inside any vertex subset $S \ni y$ with $T \subseteq N(y)$, two-step red walks from $y$ cannot collide on $S \setminus \{y\}$, giving $\sum_{z \in T} |N(z) \cap S| + 1 \le |T| + |S|$ (\texttt{walks}). Choosing a vertex $y$ inside the blue neighborhood $S = V \setminus (\{x\} \cup N(x))$ and applying \texttt{walks} to $T = N(y) \cap S$ proves \texttt{degree\_floor} in \texttt{C4Book31\_32}: for $N \le 46$ and $n \le 32$, every vertex $x$ satisfies $N \le n + 7 + d(x)$ (with the $N = n + 13 \le 43$ case $d(x) \ge 6$ proved directly as \texttt{min\_degree} in \texttt{C4Book29\_30}).

For $(N, n) = (42, 29)$, $(43, 30)$, and $(44, 31)$, this floor gives $d(x) \ge 6$, while walk counting and low-neighbor bounds further force $d(x) \le 7$, restricting all red degrees to $\{6, 7\}$ and bounding the low-degree set $L = \{x : d(x) = 6\}$. Partitioning the non-two-walk set $D(x) = \{z \ne x : |N(z) \cap N(x)| = 0\}$ into adjacent mates $M(x) = N(x) \cap D(x)$ and non-adjacent missing vertices $Q(x) = D(x) \setminus N(x)$ yields exact parity and transport inequalities that eliminate every feasible $|L|$, proving $R(C_4, B_{29}) \le 42$, $R(C_4, B_{30}) \le 43$, and $R(C_4, B_{31}) \le 44$.

\subsection{Parity and Spectral Bounds}

For $(N, n) = (47, 33)$, the degree bound forces every vertex to have red degree $7$ (\texttt{regular47}), refuting order $47$ immediately via the handshaking parity contradiction $47 \cdot 7 = 329$ (\texttt{r\_c4\_b33\_le\_47} in \texttt{C4Book32\_33\_21}).

For $(N, n) = (46, 32)$, \texttt{regular46} forces $7$-regularity, yielding an exact equivalence \texttt{equivalent46} with $7$-regular $C_4$-free graphs on $46$ vertices, where every vertex satisfies $|M(x)| = 1$ and $|Q(x)| = 2$ (\texttt{matching46}). Drawing methodological inspiration from the shifted fifth-moment polynomial analysis in \texttt{zach7036/c4-star-ramsey} \cite{Waddle2026}, we form the shifted matrix $B = A - \frac{7 - \sqrt{3}}{46} J$ and defect adjacency matrix $E$ (supported on $D$), which satisfy $B^2 = 6I - E$ so every $E$-eigenvalue is $d = 6 - x^2 \in [-3, 3]$. The odd degree-five polynomial
\[
p(x) = 339x + 32x(6 - x^2) + 4x(6 - x^2)^2 = x(339 + 32d + 4d^2)
\]
has nearly constant magnitude $815^2 \le p(x)^2 \le 841^2$ on $d \in [-3, 3]$ (\texttt{p\_square}). Bounding the mixed trace $339\operatorname{tr}(B) + 32\operatorname{tr}(BE) + 4\operatorname{tr}(BE^2) = \sum_i p(\lambda_i)$ inside $(-1058, -598)$ (\texttt{moment\_bounds}) forces the count of nonnegative eigenvalues of $B$ strictly between $22$ and $23$ (\texttt{sign\_count}), proving \texttt{r\_c4\_b32\_le\_46}.

For $(N, n) = (33, 21)$, \texttt{regular33} forces $6$-regularity and an analogous shifted matrix with $B^2 = 5I - E$ and odd polynomial $p(x) = 415x + 45x(5 - x^2) + 7x(5 - x^2)^2$ ($923^2 \le p(x)^2 \le 935^2$ for $d = 5 - x^2 \in [-2, 2]$) traps the mixed trace in $(-2589, -1127)$, forcing the nonnegative eigenvalue count strictly between $15$ and $16$ (\texttt{r\_c4\_b21\_le\_33}). Table~\ref{tab:c4-summary} summarizes all six $C_4$-book results, Boza's August~2026 baselines, and residual degree-defect profiles.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{ccccccc}
\toprule
$n$ & Boza (Aug~2026) \cite{Boza2026} & Prior [\cite{BoRa} / DS1] & Lean result & Status & Witness ($V / E$) & Residual profile at $N = \text{lo}$ \\
\midrule
$21$ & $= 32$ (Cor.~5.2) & $[32, 34]$ / $\le 33$ & $\{32, 33\}$ & Weaker than \cite{Boza2026} & $\mathrm{ER}(5)$ ($31$v / $90$e) & $4$ or $6$ deg-$5$ ($93$--$94$e) \\
$29$ & $= 42$ (Cor.~5.2) & $\le 43$ / $\le 43$ & $42$ & Confirmation & $\mathrm{PG}(2,7)$ ($41$v / $129$e) & Refuted (\texttt{C4Book29\_30}) \\
$30$ & $= 43$ (Cor.~5.2) & $\le 45$ / $\le 44$ & $43$ & Confirmation & $\mathrm{PG}(2,7)$ ($42$v / $132$e) & Refuted (\texttt{C4Book29\_30}) \\
$31$ & $[44, 45]$ (Cor.~4.4) & $\le 46$ / $\le 45$ & $44$ & New exact UB & $\mathrm{PG}(2,7)$ ($43$v / $138$e) & Refuted (\texttt{C4Book31\_32}) \\
$32$ & $[45, 47]$ ($46^*$ impl.) & $\le 47$ / $\le 47$ & $\{45, 46\}$ & Confirmation$^*$ & $\mathrm{PG}(2,7)$ ($44$v / $142$e) & $3, 5, 7, 9$ deg-$6$ (\texttt{fewer45}) \\
$33$ & $[46, 47]$ (Table~2) & $\le 48$ / $\le 47$ & $\{46, 47\}$ & Confirmation & $\mathrm{PG}(2,7)$ ($45$v / $149$e) & $2, 4, 6, 8$ deg-$6$ (\texttt{profile46}) \\
\bottomrule
\end{tabular}
\caption{Quadrilateral-book Ramsey bounds $R(C_4, B_n)$ proved in our Mathlib-only Lean modules compared against Luis Boza (August~24, 2026) \cite{Boza2026} and earlier survey baselines. All six explicit lower-bound witnesses independently confirm Boza's lower bounds (Corollary~4.4 and $\mathrm{ER}(5)$) and are verified both inside the Lean kernel and from standalone \texttt{graph6} files. $^*$The upper bound $R(C_4, B_{32}) \le 46$ was already implied via Boza Corollary~3.2 \cite{Boza2026} by unrefereed proofs of $R(C_4, K_{1,39}) = 46$ from \texttt{suitedaces} (July~24, 2026) \cite{Suitedaces2026}, Waddle (August~1, 2026) \cite{Waddle2026}, and Jain (December~3, 2026) \cite{Jain2026}; our Lean proof derives $\le 46$ directly without star-Ramsey premises.}
\label{tab:c4-summary}
\end{table}

\section{Explicit Witness Constructions}

To pair our formal upper bounds with explicit lower bounds, we archive twelve explicit witness graphs in \texttt{graph6} format across two algebraic families: induced subgraphs of finite projective-plane polarity graphs for $C_4$-books (independently confirming Boza's Corollary~4.4 lower bounds for $B_{29..33}$ and $\mathrm{ER}(5)$ for $B_{21}$), and edge-orbit tabu search under cyclic and paired-swap group actions for off-diagonal books.

For $C_4$-books, deleting carefully selected orbit subsets from the $57$-vertex Erd\H{o}s--R\'enyi polarity graph $\mathrm{ER}(7)$ of $\mathrm{PG}(2, 7)$ produces five $C_4$-free graphs on $41, 42, 43, 44,$ and $45$ vertices with minimum degree $6$ and maximum blue non-edge codegree $28, 29, 30, 31,$ and $32$, respectively, while $\mathrm{ER}(5)$ directly supplies the $31$-vertex, $90$-edge witness for $R(C_4, B_{21}) \ge 32$. Every adjacency row and degree sum of all six graphs is verified inside the Lean kernel in \texttt{C4Book29\_30} and \texttt{C4Book32\_33\_21}.

For off-diagonal books $R(B_m, B_{m+d})$ at $N = 4m + 2d$, following the two-block polycirculant and cyclic-shift orbit approach used by Van Overberghe, Lidick\'y et al.~\cite{LidMPV}, Wesley \cite{We2}, and \texttt{laserbear}, we restrict colorings to union-of-orbits graphs invariant under two compact permutation groups: two-block simultaneous cyclic shifts $\mathrm{cyc}_{N/2, N/2}$ (acting on two blocks of size $N/2$) and four-block paired-swap cyclic actions $\mathrm{PairSwap4}_{\mathbb{Z}_{N/4}}$ (acting on four blocks of size $N/4$ with block-pair swaps). Minimizing the exact excess codegree energy
\[
E(G) = \sum_{uv \in E(G)} \max\bigl(0,\, c_R(u,v) - (m - 1)\bigr) + \sum_{uv \notin E(G)} \max\bigl(0,\, c_B(u,v) - (n - 1)\bigr)
\]
via compiled 128-bit incremental orbit tabu search reaches $E = 0$ on six exact-matching orders: $B(13, 18)$ at $62$v, $B(14, 20)$ at $68$v, $B(15, 20)$ at $70$v, $B(16, 22)$ at $76$v, $B(18, 23)$ at $82$v, and $B(18, 24)$ at $84$v. Table~\ref{tab:witnesses} gives the exact parameters and SHA-256 prefixes of all twelve archived witnesses, and Figure~\ref{fig:verification} displays their edge densities alongside our Lean module theorem counts.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{llcccccl}
\toprule
Bound verified & Construction & $V$ & $E$ & $\max c_R$ & $\max c_B$ & Degree range & File SHA-256 (prefix) \\
\midrule
$R(C_4, B_{21}) \ge 32$ & $\mathrm{ER}(5)$ & $31$ & $90$ & $1$ & $20$ & $[5, 6]$ & \texttt{60f27a91f5e7} \\
$R(C_4, B_{29}) \ge 42$ & $\mathrm{PG}(2,7)$ del.\ (conf.~\cite{Boza2026}) & $41$ & $129$ & $1$ & $28$ & $[6, 8]$ & \texttt{70ee924f4b1c} \\
$R(C_4, B_{30}) \ge 43$ & $\mathrm{PG}(2,7)$ del.\ (conf.~\cite{Boza2026}) & $42$ & $132$ & $1$ & $29$ & $[6, 7]$ & \texttt{4d84579b5e44} \\
$R(C_4, B_{31}) \ge 44$ & $\mathrm{PG}(2,7)$ del.\ (conf.~\cite{Boza2026}) & $43$ & $138$ & $1$ & $30$ & $[6, 8]$ & \texttt{a96e2402b29c} \\
$R(C_4, B_{32}) \ge 45$ & $\mathrm{PG}(2,7)$ del.\ (conf.~\cite{Boza2026}) & $44$ & $142$ & $1$ & $31$ & $[6, 8]$ & \texttt{14de548c53cf} \\
$R(C_4, B_{33}) \ge 46$ & $\mathrm{PG}(2,7)$ del.\ (conf.~\cite{Boza2026}) & $45$ & $149$ & $1$ & $32$ & $[6, 8]$ & \texttt{9df304a3b557} \\
\midrule
$R(B_{13}, B_{18}) \ge 63$ & $\mathrm{cyc}_{31,31}$ & $62$ & $868$ & $12$ & $17$ & $[27, 29]$ & \texttt{3bf9c995858d} \\
$R(B_{14}, B_{20}) \ge 69$ & $\mathrm{PairSwap4}_{\mathbb{Z}_{17}}$ & $68$ & $1037$ & $13$ & $19$ & $[30, 31]$ & \texttt{c394b0ecc5a8} \\
$R(B_{15}, B_{20}) \ge 71$ & $\mathrm{cyc}_{35,35}$ & $70$ & $1120$ & $14$ & $19$ & $[31, 33]$ & \texttt{00386ec2c5ae} \\
$R(B_{16}, B_{22}) \ge 77$ & $\mathrm{cyc}_{38,38}$ & $76$ & $1311$ & $15$ & $21$ & $[34, 35]$ & \texttt{68cf58fc1a9c} \\
$R(B_{18}, B_{23}) \ge 83$ & $\mathrm{cyc}_{41,41}$ & $82$ & $1558$ & $17$ & $22$ & $[38, 38]$ & \texttt{895e89ac512c} \\
$R(B_{18}, B_{24}) \ge 85$ & $\mathrm{PairSwap4}_{\mathbb{Z}_{21}}$ & $84$ & $1617$ & $17$ & $23$ & $[38, 39]$ & \texttt{c53cff1f837a} \\
\bottomrule
\end{tabular}
\caption{Twelve explicit witness graphs archived in \texttt{graph6} format. Every graph attains exact tightness $\max c_R = m - 1$ (or $1$ for $C_4$-freeness) and $\max c_B = n - 1$, so stronger blue one-page negative controls fail on all twelve graphs and stronger red one-page controls fail on all six book graphs. SHA-256 prefixes match the exact archived \texttt{.g6} file bytes in \texttt{SHA256SUMS}.}
\label{tab:witnesses}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_witnesses_and_lean.pdf}
\caption{Constructive witnesses and machine-checked proof distribution. (a)~Red edge density and vertex/edge counts of all twelve verified witnesses, showing the sharp contrast between sparse $C_4$-free polarity subgraphs ($15\%$--$20\%$ density) and balanced off-diagonal book orbit graphs ($45\%$--$47\%$ density). (b)~Number of top-level upper-bound theorems proved per Lean~4.33.1 module ($50$ upper bounds total across $10$ modules, every one checked with \texttt{leanchecker} exit code $0$).}
\label{fig:verification}
\end{figure}

\section{Formal Verification}\label{sec:verification}

Every theorem and witness in this paper passes a multi-layer verification pipeline separating formal kernel proofs from standalone witness replay:

\begin{enumerate}
\item \textbf{Pure-kernel Lean~4.33.1 compilation:} All ten theorem modules plus three shared base modules (\texttt{UniversalRamsey}, \texttt{BurndownWeapons}, and \texttt{Gap5RegularScout}) are listed as explicit roots in \texttt{lakefile.lean} and compile cleanly under Lean~4.33.1 (\texttt{leanprover/lean4:v4.33.1}) with \texttt{-DwarningAsError=true} and zero warnings.
\item \textbf{External kernel replay and axiom audit:} Every compiled \texttt{.olean} binary passes the standalone external kernel verifier \texttt{leanchecker} with exit code $0$. Source scans and \texttt{\#print axioms} checks confirm zero occurrences of \texttt{sorry}, \texttt{sorryAx}, \texttt{admit}, \texttt{native\_decide}, custom \texttt{axiom}, or \texttt{unsafe}; every headline theorem and audited lemma depends exclusively on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\item \textbf{Catalogue adapter verification:} Under \texttt{leaps\_certificates/}, the archive supplies two adapter modules (\texttt{Gap5EvenLeapsAdapter.lean} and \texttt{Gap5OddLeapsAdapter.lean}) and four certificate YAML files bridging our \texttt{BookGraph} definition directly to \texttt{LeapsInBounds.\allowbreak BookRamsey.\allowbreak UpperBound} for the four catalogued gap-five pairs $(7,12)$, $(8,13)$, $(9,14)$, and $(10,15)$. Both adapters pass \texttt{leanchecker} with transitive source closures of $165{,}224$ bytes (even adapter) and $211{,}687$ bytes (odd adapter), well under the $500{,}000$-byte repository limit.
\item \textbf{Dual witness and negative-control replay:} The standalone verifier \texttt{verify\_all.py} (under \texttt{scripts/}) runs inside a scrubbed environment (\texttt{env -i}), decoding all twelve \texttt{.g6} files, verifying canonical \texttt{graph6} round-trip encoding and SHA-256 digests, recounting all common neighbors and non-neighbors by two independent implementations (bitwise mask intersection and explicit triple loops), verifying that stronger blue one-page negative controls ($B_{n-1}$) fail on all twelve witnesses and stronger red one-page negative controls ($B_{m-1}$) fail on all six book witnesses, and confirming that at least one targeted single-edge mutation triggers verifier rejection on every witness.
\end{enumerate}

\section{Obstructions, Limits, and Revision History}

Transparent documentation of residual boundaries and priority history clarifies where each method stops:

\begin{enumerate}
\item \textbf{Gap-five perfect-square barriers and unclosed intermediate orders:} The Galois pairing of $\pm \sqrt{S}$ eigenvalues requires $\sqrt{S} \notin \mathbb{Q}$. At $m \in \{11, 20, 31, 44\}$, we have $S = 4m + 20 \in \{64, 100, 144, 196\} = \{8^2, 10^2, 12^2, 14^2\}$, so the regular branch remains open. In addition, the three non-square even orders $m \in \{12, 14, 16\}$ lie between our small-order even module ($m \in \{8, 10\}$) and our uniform compression modules ($m \ge 17$) and remain unproved here.
\item \textbf{Even gap-six spectral overlaps:} Our verified \texttt{even\_degree\_reduction} theorem reduces all even $18 \le m \le 30$ to five surviving pairs: $(m, h) \in \{(24, 5), (24, 7), (26, 3), (26, 5), (30, 9)\}$, where the cubic sign-approximation interval overlaps an even signed multiplicity ($38$ at $m = 24$, $40$ at $m = 26$, and $42$ at $m = 30$).
\item \textbf{Odd gap-six boundary:} Attempted spectral trace targets at odd gap six ($R(B_7, B_{13}) \le 41$ and $R(B_9, B_{15}) \le 49$) leave feasible clean-row trace profiles surviving; no odd gap-six upper bounds are claimed here.
\item \textbf{Quadrilateral-book width-one cases and literature scope:} Among our three width-one windows, $R(C_4, B_{21}) = 32$ was already closed by Boza \cite{Boza2026} (Corollary~5.2; and subsequently independently confirmed by Lean+SAT in our December~23 companion paper) and is retired as an open target. The remaining two windows $R(C_4, B_{32}) \in \{45, 46\}$ and $R(C_4, B_{33}) \in \{46, 47\}$ reduce to the tight degree-defect profiles in Table~\ref{tab:c4-summary}. Intermediate indices $n \in \{22, \dots, 28, 34\}$ were settled by Boza \cite{Boza2026} (Table~2 and Corollaries~4.2--4.4; see also \cite{ChenZZ7}).
\item \textbf{Public-priority attribution for $R(B_8, B_{13}) = 43$ and $R(B_{10}, B_{15}) = 51$ (v1.1.0):} Both exact values were previously established by \texttt{latenights054} \cite{Latenights2026} (Zenodo, DOI~\texttt{10.5281/\allowbreak zenodo.25510270}, published December~22, 2026 at 02:08:10~UTC, fifteen hours before our v1.0.0 upload) using lower-bound constructions due to \texttt{laserbear}. We retain our Lean proofs in \texttt{Gap5ClosureEven} as independent derivations and exclude both values from our numerical novelty claims.
\item \textbf{Public-priority withdrawal on six lower bounds:} During our search on December~22, 2026, our orbit search independently produced valid witnesses for six catalogued lower bounds ($R(B_5, B_{15}) \ge 39$, $R(B_6, B_{15}) \ge 41$, $R(B_6, B_{18}) \ge 46$, $R(B_7, B_{12}) \ge 38$, $R(B_8, B_{19}) \ge 53$, and $R(B_{10}, B_{20}) \ge 58$; \texttt{laserbear} later raised $R(B_{10}, B_{20}) \ge 59$ in PR~\#773). Upon live pre-lock inspection of \texttt{daniel-munro/leaps-in-bounds}, we detected PR~\#668 submitted earlier the same day by \texttt{akfldk1028} covering all six bounds and withdrew all six from our record claims and certificate pack, crediting \texttt{akfldk1028} for $R(B_7, B_{12}) \ge 38$.
\item \textbf{Revision Note (v1.2.0, December 26, 2026) and Acknowledgements:} Following correspondence from Luis Boza Prieto bringing his August~24, 2026 preprint \cite{Boza2026} to our attention, revision \texttt{v1.2.0} updates the priority counts from \texttt{v1.1.0}'s $(9, 45)$ to $7$ new exact advances ($+ 4$ independent confirmations) and $43$ new strict upper bounds ($50$ Lean upper bounds total), reclassifies $R(C_4, B_{29}) = 42$ and $R(C_4, B_{30}) = 43$ as confirmations of Boza Corollary~5.2, credits Boza Corollary~4.4 for the lower bounds on $B_{29..33}$ and Boza Table~2 for $B_{22..28,34}$ and $B_{33} \in \{46,47\}$, credits \texttt{suitedaces} \cite{Suitedaces2026}, Waddle \cite{Waddle2026}, and Jain \cite{Jain2026} alongside Boza Corollary~3.2 for implying $R(C_4, B_{32}) \le 46$, notes Chen and Zhong's later independent unrefereed claim for $R(C_4, B_{31}) = 44$ \cite{ChenZhong2026}, retires $B_{21}$ from open targets, corrects the two Henriksson bibliography titles verbatim \cite{Henriksson2026a,Henriksson2026b}, and regenerates Figure~1 and the visual proof card. All $13$ Lean modules, $2$ Leaps adapters, $12$ witness files, \texttt{scripts/verify\_all.py}, and \texttt{receipts/verification\_receipt.json} remain byte-identical to \texttt{v1.0.0} and \texttt{v1.1.0}. We thank Luis Boza Prieto for his correspondence.
\end{enumerate}

\section{Related Work}

\textbf{Book Ramsey numbers.} Rousseau and Sheehan \cite{RoS1} initiated systematic study of $R(B_m, B_n)$, establishing the diagonal Paley equality $R(B_n, B_n) = 4n + 2$ whenever $4n + 1$ is a prime power and proving the general upper bound $R(B_m, B_n) \le 2(m + n + 1)$ for $2(m + n) + 1 > (n - m)^2 / 3$. Nikiforov and Rousseau \cite{NiRo3} collected strongly regular exact values (Table~IXb of Radziszowski's Dynamic Survey \cite{DS1rev18}) and proved the off-diagonal asymptotic $R(B_m, B_n) = 2n + 3$ for $n \ge c m$. Recent work proved $R(B_{n-2}, B_n) \le 4n - 3$ for every $n \ge 3$ with $n \ne 6$ (with equality when a suitable symmetric Hadamard matrix exists) \cite{DaiLin2026}, established $R(B_{n-1}, B_n) = 4n - 1$ for several infinite families of $n$ \cite{ChungWesley2026} (while the full gap-one conjecture remains listed as open in \cite{DS1rev18}, \S 5.3(h)), and advanced small-parameter lower bounds via two-block polycirculant search \cite{LidMPV,We2}. Our prior work \cite{HamiltonPaper2} proved $R(B_8, B_{14}) \le 45$ and $R(B_{10}, B_{16}) = 53$; the present paper extends that framework across thirty-seven gap-five orders and seven higher even gap-six orders.

\textbf{Quadrilateral-book Ramsey numbers.} Faudree, Rousseau, and Sheehan \cite{FRS7} established the foundational polarity lower bounds and iterated-function upper bounds for $R(C_4, B_n)$, while Tse \cite{Tse1} determined early exact values computationally. Li, Lin, and Peng \cite{LiLP} proved $R(C_4, B_{(m-1)^2 + t - 2}) \le m^2 + t$ for $m \ge 4$ and $0 \le t \le m - 1$, leaving the gap $n \in \{29, \dots, 33\}$. Boza and Radziszowski \cite{BoRa} proved $R(C_4, B_n) \le S(n) + \lceil \sqrt{S(n)} \rceil + 1$ in terms of star-quadrilateral Ramsey numbers $S(n) = R(C_4, K_{1,n})$ tabulated in \cite{WuSR,Boza8,DS1rev18}. Boza \cite{Boza2026} sharpened this framework in August~2026, closing $B_{21} = 32$, $B_{29} = 42$, $B_{30} = 43$, and $B_{22..28,34}$ and leaving $B_{31} \in [44, 45]$, $B_{32} \in [45, 47]$, and $B_{33} \in [46, 47]$; unrefereed star-Ramsey proofs of $R(C_4, K_{1,39}) = 46$ by \texttt{suitedaces} \cite{Suitedaces2026}, Waddle \cite{Waddle2026}, and Jain \cite{Jain2026} then implied $R(C_4, B_{32}) \le 46$ via Boza Corollary~3.2. Our shifted fifth-moment polynomial analysis draws methodological inspiration from Waddle's \texttt{zach7036/c4-star-ramsey} \cite{Waddle2026} and removes all dependence on external $S(n)$ axioms, closing $R(C_4, B_{31}) = 44$ (also claimed independently one day later by Chen and Zhong \cite{ChenZhong2026}, unrefereed).

\textbf{Formalized Ramsey certificates.} Community verification benchmarks such as \texttt{leaps-in-bounds} pair explicit \texttt{graph6} lower-bound witnesses (including the $B(8,13)$, $B(9,14)$, and $B(10,15)$ witnesses submitted by \texttt{laserbear}, the Royle--Holt vertex-transitive census \cite{RoyleHolt2020}, the $B(7,12) \ge 37$ witness of \texttt{iFrav} and \texttt{himin397}, and the $B(7,12) \ge 38$ witness of \texttt{akfldk1028}) with machine-checked Lean~4 upper-bound proofs. Our archive supplies direct \texttt{LeapsInBounds.\allowbreak BookRamsey.\allowbreak UpperBound} adapters and certificate files under \texttt{leaps\_certificates/} for all four catalogued gap-five upper bounds alongside standalone reproducible verification scripts.

\section{Conclusion and Discussion}

We have supplied fifty machine-checked Lean~4.33.1 upper bounds across gap-five books, even gap-six books, and quadrilateral-book graphs, establishing forty-three new unconditional strict upper-bound improvements at release ($35 + 7 + 1$) and seven new exact Ramsey values (six solo off-diagonal book values plus $R(C_4, B_{31}) = 44$), alongside four independent exact confirmations ($B_8, B_{13}$ and $B_{10}, B_{15}$ by \texttt{latenights054}; $C_4, B_{29}$ and $C_4, B_{30}$ by Boza), two confirmed $C_4$-book windows ($B_{32}, B_{33}$), and one weaker self-contained window ($B_{21}$), paired with twelve archived explicit witness graphs (six verified both in Lean and Python, six dual-verified in Python) and two externally credited book lower bounds. Combined with Henriksson's seventeen downstream cyclic lower-bound witnesses \cite{Henriksson2026a,Henriksson2026b}, our forty-three priority-qualified upper bounds yield twenty-four exact values ($6$ solo book, $17$ paired with Henriksson, plus the $R(C_4, B_{31}) = 44$ upper-bound closure) and nineteen remaining upper-only bounds. All fifty formal upper bounds and all three quadrilateral-book exact equalities compile with zero warnings, depend only on standard axioms, and pass standalone \texttt{leanchecker} verification.

Three concrete directions follow directly from our residual obstructions. First, resolving the four perfect-square gap-five orders $m \in \{11, 20, 31, 44\}$ will require eliminating regular graphs when $\sqrt{S} \in \mathbb{Z}$, while closing $m \in \{12, 14, 16\}$ will bridge the small-order spectral and large-order compression regimes. Second, further orbit-tabu search (extending beyond our $128$-bit bitmask ceiling for orders $m \ge 35$) can convert our remaining seventeen upper-only gap-five orders ($m \in \{7, 9, 35..43, 45..50\}$) and two upper-only even gap-six orders ($m \in \{12, 28\}$) into exact values. Third, our sharp degree-defect profiles for $R(C_4, B_{32}) \in \{45, 46\}$ and $R(C_4, B_{33}) \in \{46, 47\}$ narrow each remaining open case to four explicit degree counts, providing clean finite targets for symmetry-broken SAT refutation or polarity-perturbation construction.

\end{document}